\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[top=24mm,bottom=24mm,left=25mm,right=25mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,62,94}
\definecolor{link}{RGB}{11,83,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link,
            bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\hypersetup{pdftitle={Six common neighbours in the cubic norm graph},pdfauthor={Bernardo Quintero}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\title{Six common neighbours in the cubic norm graph}
\author{Bernardo Quintero\quad
  \href{https://orcid.org/0009-0001-4667-150X}{\small ORCID 0009-0001-4667-150X}}
\date{\small 30 December 2026}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathbb E}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathcal N}
\newcommand{\Z}{\mathbf Z}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\divi}{div}

\begin{document}
\maketitle
\begin{abstract}
Four vertices of the cubic norm graph have at most six common neighbours.
Fix three of the vertices and colour their common neighbours.
How many colours are needed to prevent a fourth vertex from picking out
six of the same colour? For every sufficiently large field and every
smooth triple, the answer is two, three or at least six.
A quartic decides the two-colour case. We classify all optimal
colourings in the first two cases and determine the chromatic
number for almost all triples. We also find the independence ratio
up to a uniform vanishing error. When the field order is zero or
two modulo three we obtain the exact independence number.
The key is that the six points satisfy one addition law on a quotient
of a generalized Jacobian. The same geometry explains why the two
residual pairs of a simple four by four grid split together, and why
fixing a three by three grid produces copies of the Pappus graph.
\end{abstract}

\section{Introduction}

A fourth vertex of a norm graph can single out six points from a set
of about $q$ common neighbours. These six-point sets might look like
random subsets. In one respect they do behave this way. We can test
any five of the points against arbitrary sets and obtain the expected
asymptotic count. Yet for a positive proportion of the initial triples
we can colour the points red and blue so that \emph{every} six-point
set has an odd number of red points.

We work with the completed bipartite version of the cubic projective
norm graph. Let $K=\F_q$, $L=\F_{q^3}$ and $N=N_{L/K}$.
The rows and columns are two copies of the nonzero vectors of $L^2$
modulo multiplication by a scalar of norm one. The edge condition is
\begin{equation}\label{eq:edge}
                    N(\det(X,Y))=1.
\end{equation}
Each part has $(q^3+1)(q-1)$ vertices. Removing the direction at
infinity gives the affine bipartite norm construction, up to the choice
of signs and labels. We use the completion so that changes of
projective coordinate act on the graph.

Write $\NN(P)$ for the common neighbours of three ordered rows
$P=(P_1,P_2,P_3)$ in distinct directions. Send the directions to
$\infty,0,1$, in order. In this coordinate $\NN(P)$ is given by
\begin{equation}\label{eq:aff}
                  N(x)=u,\qquad N(1-x)=v,\qquad u,v\in K^* .
\end{equation}
Call $P$ \emph{smooth} if there is no $a\in\overline K$ with
$u=a^3$ and $v=(1-a)^3$. This excludes a proportion $O(q^{-1})$
of the triples. For a smooth triple $m=|\NN(P)|=q+O(\sqrt q)$.

Let $\HH_P$ be the six-uniform hypergraph on $\NN(P)$ whose edges
are the six-element sets $\NN(P,X)$ obtained by adjoining a fourth
row $X\notin P$. We count a set only once in the hypergraph.
Colourings forbid monochromatic edges. All estimates are uniform in
the characteristic.

\begin{thm}\label{thm:colour}
For all sufficiently large $q$ and every smooth $P$,
\[
                    \chi(\HH_P)\in\{2,3,6,7,8,9,10\}.
\]
Two colours suffice exactly when
\begin{equation}\label{eq:quartic}
                  (1-z)^2(z^2-u)-vz^2=0
\end{equation}
has no root in $K$. In every proper two-colouring both classes have
size $m/2$ and every edge meets each in an odd number of points.
If more than three colours are needed, any five-colouring has
$\gg q^4$ monochromatic edges and six colours suffice after the
deletion of at most $6\sqrt m$ vertices.
\end{thm}

For example, as $q$ runs through primes congruent to one modulo three,
the limiting fractions of triples requiring two, three and six colours
are $3/8$, $5/24$ and $5/12$. Together these account for almost all
triples.

\begin{thm}\label{thm:fractions}
For sufficiently large $q$, choose $P$ uniformly among smooth ordered triples in distinct
directions. Put
\[
 s_q=\begin{cases}5/8&q\ \text{odd},\\1/2&q\ \text{even},\end{cases}
 \qquad
 r_q=\begin{cases}2/3&q\equiv1\pmod3,\\0&\text{otherwise}.\end{cases}
\]
The probabilities that $\chi(\HH_P)$ equals $2,3,6$, respectively, are
\[
                    1-s_q,\qquad s_q(1-r_q),\qquad s_qr_q
\]
up to $O_\epsilon(q^{-1/2+\epsilon})$ for every $\epsilon>0$.
For $q\not\equiv1\pmod3$ every smooth triple admits three colours.
\end{thm}

How many columns can we keep without containing an edge?
Write $\alpha(\HH_P)$ for this maximum. For two residue classes
of field orders the same quartic answers the question exactly.

\begin{cor}\label{cor:exactintro}
For every sufficiently large $q\not\equiv1\pmod3$ and every smooth
triple $P$,
\[
     \alpha(\HH_P)=
     \begin{cases}
       m/2   &\text{if \eqref{eq:quartic} has no root in }K,\\
       m/3+1 &\text{otherwise}.
     \end{cases}
\]
\end{cor}

The extra point in the second line is essential. One may keep an
entire residue class of a suitable homomorphism and add a point
from one of the other two classes. Two extra points always create
an edge once the field is large enough.

In general the answer depends on a finite abelian group and
one element of it. Theorem~\ref{thm:independent} gives the
asymptotic densities, which are $1/2,1/3,1/4$ or lie between
$1/6$ and $1/5$. For the first three cases
Theorem~\ref{thm:exact} gives an exact formula.
Corollary~\ref{cor:rigid} describes all optimal colourings
when two or three colours suffice and are necessary.

\subsection*{Two ways to extend a grid}

Call a complete bipartite subgraph with $r$ specified rows and $s$
specified columns an $r$ by $s$ grid. Given a four by four grid, we
can look for further rows or for further columns. Each search leaves
a quadratic problem, since in each direction there are six solutions
over $\overline K$, counted with multiplicity. We call the grid
\emph{simple} if both sets of six solutions are reduced.

\begin{thm}\label{thm:sync}
In every simple four by four grid the two remaining rows and the
two remaining columns form isomorphic Galois sets. In particular
either both searches give two further rational vertices or neither
gives any.
\end{thm}

To see the configuration behind this result, fix just three rows $P$
and three columns $Q$ forming a grid. The \emph{extension graph} has
parts $\NN(Q)\setminus P$ and $\NN(P)\setminus Q$, with the original
incidences. Its edges complete the grid to order four. In the following
statement, general means outside an algebraic exceptional set of lower
dimension and bounded complexity in the parameter space of the grids.

\begin{thm}\label{thm:pappus}
For a general three by three grid over $K$, deleting $O(1)$ vertices
and $O(1)$ edges from its extension graph leaves
\[
              q/54+O(\sqrt q)\ \text{copies of the Pappus graph}
       \quad\text{and}\quad q/2+O(\sqrt q)\ \text{isolated edges}
\]
as its components containing edges. The Pappus graph has two copies
of $\F_3^2$ as its parts, with $(i,k)$ incident to $(j,l)$ if $k+l=ij$.
\end{thm}

Thus about half the edges lie in Pappus components. The field
$\F_3$ here labels the incidence table in every characteristic.

\subsection*{Context and method}

The common-neighbour bound goes back to the projective norm graph of
Alon, R\'onyai and Szab\'o~\cite{ARS}. In the cubic case Ball and
Pepe~\cite[Theorem~2.4]{BP} excluded $K_{5,5}$ for $q\ge7$.
Grosu~\cite{Gro} found $K_{4,6}$ for infinitely many primes.
Bayer, M\'esz\'aros, R\'onyai and Szab\'o~\cite{BMRS} studied common
neighbours of pairs, triples and quadruples and proved the existence
of $K_{4,6}$ for $q\ge5$. The two earlier accounts treat
characteristics other than two and three~\cite[Theorem~2]{BMRS19}
and the remaining cases~\cite[Theorem~1.3]{MRS}. The Singer
construction in~\cite[equation~(6)]{MRS} starts from a singular
parameter in our coordinates. With $x=-X$ it gives $u=v=-1$.
Indeed $a=-\zeta$ works for any root of $\zeta^2+\zeta+1=0$.

In an online manuscript, Kravatskiy~\cite{K} gives full symmetric
monodromy for the common-neighbour problem and an asymptotic count
of labelled $K_{4,6}$ over all characteristics. Our questions concern
the dependence among neighbourhoods through fixed vertices.
The results are local to this construction. The extremal number of
$K_{4,4}$ in arbitrary graphs remains open.

The common neighbours of three rows lie on a curve of genus one.
The usual group law on that curve gives only one of two constraints on
a set of six points. In Sections~\ref{sec:curve} and~\ref{sec:sections}
we recover the missing constraint from the leading terms at six poles.
On passing to a quotient of degree three it becomes linear. This gives
a direct way to move the points in triples, which proves the grid
results in Section~\ref{sec:grids}.

We then keep track of both constraints in one group.
Section~\ref{sec:law} establishes the addition law and the count
with five tests. Section~\ref{sec:add} transfers the independence and
colouring questions to finite groups. Sections~\ref{sec:test}
and~\ref{sec:freq} determine the relevant divisibilities and count the
triples. The last step uses a moving pair of poles to control the
few points that a circle colouring can miss. Finally we count
completions through any two prescribed columns in
Section~\ref{sec:pin}. This turns the first three asymptotic
densities into exact maxima in Section~\ref{sec:exact}.

\section{Three prescribed rows}\label{sec:curve}

Over $\overline K$ our three embeddings of $L$ give three factors.
A vertex is a triple of nonzero vectors in dimension two, modulo
rescaling by three scalars with product one. Thus it specifies
a direction in each factor and one nonzero scalar. The edge equation
is the product of the three determinants equal to one.
Frobenius acts on the coordinates by raising entries to the $q$th
power and cyclically permuting the three factors. Its fixed points
are precisely the original vertices, since $N:L^*\to K^*$ is onto.

We may apply a change of basis in each factor to the vectors on both
sides, compensating for the determinant by scaling one side. For
rational data the three basis changes can be taken conjugate. In
particular put the prescribed directions at $\infty,0,1$ in each
factor. Incidence with the first row fixes the scalar of a column.
The remaining conditions become
\begin{equation}\label{eq:split}
           \prod_{i=0}^2 x_i=u,\qquad \prod_{i=0}^2(1-x_i)=v .
\end{equation}
The two constants are ratios of the three row labels times fixed
nonzero factors. Hence, conditional on the directions, the labels
of a uniform triple give independent uniform $u,v\in K^*$.

\subsection{The two field structures}

Let $C_0$ be the curve cut out by homogenizing
\eqref{eq:split} in $(\PP^1)^3$ with the ordinary field structure.
The curve $C$ of common columns has the same geometric equations,
with rationality operator $\sigma F$, where $F$ is ordinary
$q$-power Frobenius and $\sigma$ is the cyclic coordinate permutation
in the direction prescribed by descent. We call $C_0$ the split model.
Writing $x_i$ in a $K$-basis of $L$ and its conjugates realizes this
descent directly in the affine chart.

The six permutations of $(\infty,0,1)$ form the entire boundary $H$.
At each one the vanishing finite factors of the two products give
independent differentials. In the affine part, the gradients are
dependent exactly when all $x_i$ coincide. Thus smoothness is the
condition of the introduction, and the singular parameter pairs lie on
a curve of bounded degree. Fixing one affine coordinate determines the
sum and product of the other two, so the intersection always has
dimension one.

For smooth parameters this complete intersection of two divisors of
type $(1,1,1)$ is geometrically connected. Indeed the Koszul resolution
gives $H^0(\OO_{C_{\overline K}})=\overline K$, since
$\OO(-1,-1,-1)$ has no cohomology and $\OO(-2,-2,-2)$ has none
below degree three. Adjunction gives genus one. The two orbits of
$\sigma$ on $H$ are degree-three places $H_+,H_-$ on $C$, indexed so that
$(\infty,0,1)$ lies in $H_+$. There is no rational point at infinity. Thus $C(K)=\NN(P)$ and the
Hasse--Weil bound gives $|m-q-1|\le2\sqrt q$.

Use $O=(\infty,0,1)$ as origin of the elliptic curve $E=C_0$ and
put $d=(\infty,1,0)$. The action of $\sigma$ has no fixed points,
so it is translation by $h=\sigma O$ of order three. Indeed, subtracting
the identity from any nonidentity automorphism fixing the origin
gives a surjective endomorphism, and every translate of that
automorphism would have a fixed point. In particular
\begin{equation}\label{eq:coset}
 C(K)=\{y\in E(\overline K):(F-1)y=-h\},\qquad
 H=\sum_{j=0}^2\bigl([jh]+[d+jh]\bigr).
\end{equation}
Here and below $[y]$ denotes a point in a divisor. The elliptic sum
of $H$ is $3d$. The coordinate $x_0$ has degree two with pole divisor
$[O]+[d]$. Its deck involution exchanges the other two coordinates and
acts by $y\mapsto d-y$, since all fibres have the same elliptic sum.
This is a separable map even in characteristic two.

Put $B=E/\langle h\rangle$, write $\pi:E\to B$ for the quotient
and let $b=\pi O$, $b'=\pi d$. The quotient is an \'etale isogeny,
including in characteristic three. It is also the quotient of $C$
by $\sigma$, with ordinary field structure downstairs. The function
\[
                           s=x_0+x_1+x_2
\]
descends to $B$, where it has simple poles at $b,b'$ and degree two.
The induced involution is $z\mapsto b+b'-z$. In particular $s$ is
separable. Given $s,u,v$ the unordered coordinates upstairs are
determined, since the middle elementary symmetric function is
$v-1+s+u$.

\subsection{A fourth row}

For later use, take any four rows with distinct directions in each
factor. Their four determinant products, as functions of the column
directions, are sections of $\OO(1,1,1)$ without a common zero.
Indeed one cannot match the direction of all four rows in only three
factors. The associated map $(\PP^1)^3\to\PP^3$ is finite by ampleness,
of degree $(1,1,1)^3=6$. Each fibre has length six by intersection
theory. The fibre over $[1:1:1:1]$ gives the common columns, since
one then recovers their scalar uniquely. The same argument works
with the parts exchanged. Distinct rational rows with a common
column necessarily have different directions, by~\eqref{eq:edge}.

A general four-row fibre is simple in every characteristic. At the
origin of an affine test chart the four sections, normalized to
value one, have the form $\prod_i(1+a_{ri}z_i)$ with independent
parameters $a_{ri}$. The four triples of derivatives are generically
affinely independent. This gives generic separability, and varying
the four row scalars varies the target freely. Moreover two different
columns with a shared direction in one factor have at most seven
parameters together. Each common row has at most two further
parameters, since the second incidence after the first is nonconstant
unless all directions agree, when the pair has no common row.
Thus the data of such a pair and four incident rows have dimension
at most fifteen, less than the sixteen parameters of four rows.
Consequently the six columns generically have distinct directions
in every factor.

\section{The missing condition on six points}\label{sec:sections}

Six points cut out by a fourth row must sum to $3d$ on $E$.
There are too many sextuples with this sum. They form a
five-dimensional family, while a row has only four parameters.
We find the extra equation by reading off the principal parts of
a function at the six boundary points.

\subsection{A cubic in the complete linear series}

Use $L(H)$ for the space of functions with poles bounded by $H$.
A nonzero $f\in L(H)$ represents the effective divisor
$H+\divi f$. The functions in this six-dimensional space have the form
\[
               f=a+\sum_i p_i x_i+\sum_i v_i x_jx_k,
         \qquad \{i,j,k\}=\{0,1,2\}
\]
where the subscripts $j,k$ in the last sum complement $i$.
At $(x_i,x_j,x_k)=(\infty,0,1)$ the coefficient of $x_i$ in the
principal part is
\[
                             w_{jk}=p_i+v_j.
\]
These six coefficients vanish together just when the $p_i$ are
constant and all $v_i$ have the opposite value. The corresponding
function is constant by~\eqref{eq:split}. Riemann--Roch now proves the
description of $L(H)$. The sole linear relation among the six
coefficients is
\begin{equation}\label{eq:linear}
                w_{01}+w_{12}+w_{20}=w_{02}+w_{21}+w_{10}.
\end{equation}

A fourth row in finite directions $r_i$ contributes a section
\begin{equation}\label{eq:fourth}
                  f=\prod_i(r_i-x_i)-a_0,\qquad a_0\ne0.
\end{equation}
Here $a_0$ records its scalar. We require the row to have directions
distinct from those of the anchors in each factor, as happens
automatically for rational rows outside $P$ meeting the common neighbourhood. Thus $w_{jk}=r_j(1-r_k)$ and
\begin{equation}\label{eq:cubic}
                   w_{01}w_{12}w_{20}=w_{02}w_{21}w_{10}.
\end{equation}

\begin{lem}\label{lem:inverse}
The support of~\eqref{eq:cubic} in $\PP L(H)$ is an irreducible
hypersurface. A general point of it comes from a unique fourth row
by~\eqref{eq:fourth}. The excluded set has dimension at most three.
\end{lem}

\begin{proof}
Suppose all $w_{jk}$ are nonzero. The six pairs $j\ne k$ form a
cycle between two copies of $\{0,1,2\}$. Equation~\eqref{eq:cubic}
is exactly the consistency condition for solving $w_{jk}=a_j b_k$
around the cycle. The factors are unique up to reciprocal scaling.
Equation~\eqref{eq:linear} says $\det(\mathbf1,a,b)=0$.
If neither vector is constant and they are independent there are
unique nonzero $\lambda,\mu$ with $\lambda a+\mu b=\mathbf1$.
Taking $r=\lambda a$ gives $r_j(1-r_k)=\lambda\mu w_{jk}$.
After this change of scale the difference between $f$ and the
product in~\eqref{eq:fourth} has no poles, so it is constant.
We recover a unique row whenever $a_0\ne0$.

Projectively the pair $([a],[b])$ describes the six nonzero
coefficients up to common scale. A constant vector or a proportional
pair leaves at most two parameters, and the constant term of $f$
adds at most one. A zero in one product of~\eqref{eq:cubic} forces
a zero in the other, again giving dimension at most three by
\eqref{eq:linear}. The case $a_0=0$ also has at most three parameters.
The cubic is nontrivial on~\eqref{eq:linear}, so every component has
dimension four. The open part just described is parametrized
birationally by an open set of the row space. This proves the lemma.
\end{proof}

\subsection{A linear equation after taking the norm}

The product $f(f\circ\sigma)(f\circ\sigma^2)$ descends to a function
$g$ on $B$. Write $D_B=3[b]+3[b']$. Taking this norm defines a map
\[
             \PP L(H)\longrightarrow\PP L(D_B),\qquad [f]\mapsto[g].
\]
The zero divisor of the section downstairs is the pushforward of
the zero divisor upstairs. There are only finitely many lifts of
a given effective divisor through $\pi$, and a divisor determines its
section up to scale. The map is therefore finite by properness and
surjective since both spaces have dimension five.

At the two poles of $s$ the leading coefficients of $g$ relative
to $s^3$ are the two products of~\eqref{eq:cubic}. In particular the
cubic is the inverse image of the hyperplane
\begin{equation}\label{eq:hyper}
                         (g/s^3)(b)=(g/s^3)(b').
\end{equation}
The evaluations are independent by Riemann--Roch. A general section
in this hyperplane has six simple zeros away from the poles.
For example, products of three general factors $s-c_i$ have this
property by separability. The exceptional set of Lemma~\ref{lem:inverse}
has image of dimension at most three. Hence for a general section
of~\eqref{eq:hyper} \emph{every} lift lying in $|H|$ gives a row.

\begin{thm}\label{thm:shifts}
Fix a smooth triple $P$. Let $y_1,\ldots,y_6$ be the geometric common
columns of $P$ and a general fourth row $X$. They have distinct images
on $B$. The six-point sets of further rows obtained by choosing one
point in each of their six $\sigma$-orbits are exactly
\begin{equation}\label{eq:code}
    \{\sigma^{k_i}y_i:1\le i\le6\},
    \qquad k_i\in\F_3,\qquad k_1+\cdots+k_6=0.
\end{equation}
Each set comes from exactly one row with directions distinct from those of $P$ in each factor. If the data and the six columns
are rational over $K$, all $243$ rows are rational over $K$.
\end{thm}

\begin{proof}
Finiteness of the norm map and Lemma~\ref{lem:inverse} show that
a general row maps to a general section of~\eqref{eq:hyper}.
Adding $k_i h$ to the $i$th point preserves the divisor class
upstairs precisely when $(\sum_i k_i)h=0$. This proves the assertion
over $\overline K$. Over $K$, $\sigma$ commutes with $\sigma F$,
so uniqueness gives rationality.
\end{proof}

Thus two opposite changes in the exponents preserve four of the
columns. For a small example take $q=67$, $\theta^3=-2$ in $L$, and
$(u,v)=(65,3)$. Write $a+67b+67^2c$ for $a+b\theta+c\theta^2$ with
digits between $0$ and $66$. Start with
\[
                 67,\quad7979,\quad28512,\quad78091,\quad
                      79769,\quad153193
\]
and apply the $67$th power to the last point. With these origins the
six points satisfy $N(x-190123)=30$. The accompanying table lists the
$243$ rows. It can be checked against all $84$ common columns of $P$.

\section{Extending two kinds of grid}\label{sec:grids}

\subsection{The two residual pairs}

\begin{proof}[Proof of Theorem~\ref{thm:sync}]
First take a general grid. Write its rows as $P,X$ and its columns
as $y_1,\dots,y_4$. Denote the residual columns by $y_5,y_6$.
The two rows obtained by making the changes
\[
                (y_5,y_6)\longmapsto
                (\sigma y_5,\sigma^{-1}y_6)
             \quad\text{or}\quad
                (\sigma^{-1} y_5,\sigma y_6)
\]
in Theorem~\ref{thm:shifts} still meet the first four columns.
Together with $P,X$ they exhaust the six possible rows.
Interchanging $y_5,y_6$ interchanges the two choices. This identifies
the two pairs equivariantly, since the cyclic shift is defined over
the field of the ordered data.

We extend the identification to all simple grids. Work on the open
set of ordered row quadruples in coordinatewise distinct directions
with simple column fibre. The family of fibres is finite, by properness
and finite fibres, and \'etale on this open set by the Jacobian
criterion. Ordering four distinct columns gives a finite \'etale cover.
Impose also distinct directions of the four columns in each factor
and simplicity on the row side. This open variety is smooth. Each
nonempty component dominates the row space, since an \'etale map is
open. At the generic point, with function field $F_0$, normalize
the three directions over $F_0\otimes_K L$. The cyclic permutation
$\sigma$ commutes with the Galois action, which permutes the factors
cyclically. Thus the preceding argument applies there even if a
particular grid has no smooth triple in the indicated position. Both residual pairs give finite \'etale algebras. Over a
normal integral base such an algebra is the integral closure of
the base in its generic algebra, so the generic identification
extends over each component. This proves the assertion.
\end{proof}

The simplicity hypothesis matters. In $\F_{19}[\theta]/(\theta^3+2)$
use the digit convention above with base $19$. Give the rows
$2166,3472,3249,1444$ scalar one. Their common columns are exactly
$\infty,0,1,57$ with respective labels $1,9,8,6$, using
$N(x-y)=b_y$ at finite columns and the unit label at infinity.
These columns have two more common rows, $4079$ and $6519$.
The columns at $0$ and $\infty$ are double solutions.
The finite check supplied with the paper enumerates both fibres.

\subsection{Three points held fixed}

Fix a smooth $P$ and three general columns $Q=(y_1,y_2,y_3)$ on
its curve. Put $D=\sum_{i=1}^3[\pi y_i]$. After imposing these
three zeros, the sections of~\eqref{eq:hyper} form a pencil with
moving part in $|D_B-D|$. Indeed this line bundle has degree three
and the evaluations at $b,b'$ are independent. It embeds $B$ as
a plane cubic. The pencil is projection
\[
                              j:B\longrightarrow\PP^1
\]
from a point on the line through the images of $b,b'$.

Here are two generality checks. First fix the class of $D$ and
vary $D$ in its complete linear series. Multiplication by the
section with zeros $D$ changes the two coefficients in the condition
on the moving part by its respective values at $b,b'$. Their ratio
ranges freely by Riemann--Roch in degree three. Thus the centre is
a general point of the specified line. The third intersection with
the cubic is distinct from $b,b'$ for a general class of $D$, since
the degree-three embedding line bundle varies freely in $\Pic^3(B)$.
The centre avoids the cubic and the finitely many flex tangents.
Indeed flexes satisfy a fixed multiplication-by-three equation in
the elliptic group, and the specified line itself is no tangent.
Consequently the pencil has no base point, and each branch fibre
consists of a double and a simple point. The map is separable, since
a purely inseparable map of degree three in characteristic three
would have triple fibres.

Second, we may exclude coincidences of directions among all eighteen
lifts of the six zeros. Equality of a coordinate at distinct points
pairs them by its deck involution. It therefore gives opposite images
$z,b+b'-z$ on $B$. For distinct images the two vanishing conditions
are independent on~\eqref{eq:hyper}, since evaluation at these two
points and at $b,b'$ is surjective in degree six by Riemann--Roch.
Varying $z$ leaves dimension at most three. A coincidence within
one orbit requires $2z=b+b'$, which gives only finitely many
possible zeros and again a locus of dimension at most three.

Thus all bad sections of~\eqref{eq:hyper} together have dimension at
most three. Marking three of their zeros, including choices of lifts, has
finite fibres. For general $Q$ at most finitely many such sections
remain, by the dimension theorem. All bounds on these exceptional
sets are absolute. For clarity, the equations for the curve, the
six principal parts, the norm and the marked zero divisors use
boundedly many variables of bounded degree. A quotient orbit can be
recorded by its three translates. The bad divisors can be described
by recording repeated points or a lift in the closed exceptional
locus of Lemma~\ref{lem:inverse}. Triple contact can be tested by
a section vanishing on a length-three jet of the smooth curve.
Projection and the degree bound for intersections give bounded
complexity for these conditions in each chart, independently of the
field. Equivalently, one can apply constructibility to the families
over $\Z$ and use a fixed finite description of the resulting loci.
Thus at most $O(1)$ pencil values are lost for a general pinned grid.

Now a good value of $j$ gives three more quotient points. The nine
points above them on $C$ form three blocks. Choose one lift per
block so that the six points including $Q$ have sum $3d$. This is
possible because their projected sum is $\pi(3d)$ and a single
shift can correct it. By~\eqref{eq:code} the additional rows through
$Q$ are parametrized by triples
\[
                  (k_0,k_1,k_2)\in\F_3^3,\qquad k_0+k_1+k_2=0 .
\]
Such a triple is uniquely of the form $k_i=ij-l$. The incidence
with a column $(i,k)$ is just $k+l=ij$, as claimed. This graph is
connected. Two points in different blocks lie on a common line,
and two in the same block can be joined through a third block.

Different pencil values have disjoint moving columns and different
rows. There are no further rational edges touching a good component.
A rational moving column, together with $Q$, has six geometric common
rows, three prescribed and three just found. Each additional rational
row in turn has exactly the three indicated geometric neighbours
outside $Q$. Only those fixed by Frobenius remain in the rational graph.
Rational columns above exceptional values number $O(1)$ and each
supports at most three extension edges. This also handles the other
lifts of the three fixed quotient points by discarding their images
under the moving pencil.

\subsection{Counting the components}

\begin{proof}[Proof of Theorem~\ref{thm:pappus}]
Consider the degree-nine cover $j\circ\pi$ on $C$. Over
$\overline K$ the monodromy commutes with $\sigma$ and preserves
the three blocks. A transversal giving an incident row must go to
another such transversal. The action on columns therefore lies in
\[
 \Gamma=\{(i,k)\mapsto(\rho(i),k+v_i):
             \rho\in S_3,\ v_i\in\F_3,\ \textstyle\sum v_i=0\}.
\]
This group has order $54$. The same containment holds arithmetically
because $P,Q$ are rational and each row is determined by its neighbours.

Let $G_0$ be the geometric group. In the completed local field at a
branch value, with algebraically closed residue field, one sheet of
$j$ is unramified and the other two split over a quadratic extension.
The \'etale map $\pi$ adds no local extension. Thus all nontrivial
inertia groups have order two, including in characteristic two.
There is ramification by Riemann--Hurwitz. The action on blocks
is transitive with a transposition, hence is $S_3$. Transitivity on
nine letters now leaves just $18$ and $54$ for $|G_0|$.

If $|G_0|=18$, the shift kernel is an $S_3$-invariant line.
A three-cycle acts trivially on this line, so the shifts are constant
and central. Each transposition has just one involutory lift.
The product of two lifts of distinct transpositions has order three,
since any element above a three-cycle has cube one. Thus the two
involutions generate a copy of $S_3$ containing all involutions of
$G_0$. This contradicts generation by inertia, as $\PP^1$ has no
nontrivial connected \'etale cover. Both geometric and arithmetic
groups are therefore $\Gamma$.

There are two useful covering curves. Let $Z$ be the smooth projective
Galois closure. It is geometrically connected since the two groups
coincide. If $d_t$ is the different exponent at the double point
over a branch value $t$ of $j$, then $\sum_t d_t=6$ by
Riemann--Hurwitz for $j$. In the Galois closure the same quadratic
local extension occurs $27$ times above each such value, giving
\[
                         2g(Z)-2=-2\cdot54+27\cdot6=54 .
\]
For the second curve take the action on the $27$ edges. It is
transitive since at a fixed point the shifts vanishing on its
block permute the three incident lines transitively. An inertia
involution fixes exactly three edges. Indeed it exchanges two
point blocks and fixes the third pointwise. For each fixed point
just one of its three incident lines is fixed, since along the
two interchanged blocks the entries of a fixed line must differ
by a prescribed shift and have prescribed sum. The other $24$
edges form twelve pairs. The smooth projective curve $W$ for this
action therefore satisfies
\[
                         2g(W)-2=-2\cdot27+12\cdot6=18 .
\]
Using different exponents here accounts for wild ramification.

A Frobenius element fixing an edge fixes a point and its entire
transversal as a set. If it fixes the three blocks, it fixes that
transversal pointwise and so is the identity. Otherwise it interchanges
two blocks, with all shifts zero in coordinates based at the fixed
transversal. Its rational subgraph consists of three independent
edges, one for each point of the fixed block.

Over a good rational value a fully rational component contributes
$54$ points to $Z(K)$ and every other fibre contributes none.
The Weil bound gives $(q+1)/54+O(\sqrt q)$ full components.
The same bound for $W$ gives $q+1+O(\sqrt q)$ rational edges.
Only $O(1)$ points are lost from either count in excluded fibres.
Subtracting $27$ edges for each full component gives the asserted
number of isolated edges.
\end{proof}

\section{One addition law for the six columns}\label{sec:law}

We return to a single smooth triple $P$. Its six-point sets were
recognized by two tests, linear equivalence of divisors upstairs
and equality of leading coefficients downstairs. Combining the
tests in a single group will allow us to pass from the sparse set
of columns to a dense problem in that group.

\subsection{The group}

Let $U=C\setminus H$ and choose $o\in U(K)$. Use rational degree-zero
divisors on $C$ supported in $U$, allowing closed points of every
degree. Form their quotient $G$ by the principal divisors of rational
functions $f$ regular and nonzero on $H$ with
\begin{equation}\label{eq:ray}
                          f(H_+)=f(H_-).
\end{equation}
Evaluation on a divisor means the product of values with their
multiplicities, taking norms from residue fields. There is an exact
sequence
\begin{equation}\label{eq:ext}
          1\longrightarrow K^*\longrightarrow G
             \longrightarrow \Pic^0(C)(K)\longrightarrow0.
\end{equation}
Indeed the kernel records the ratio of the two evaluations.
All ratios occur by weak approximation and surjectivity of the
finite-field norm. Every ordinary class has a rational divisor
representative away from $H$, by the rational base point and moving
the support. On degree-zero classes the translation in the twist
cancels, so $\Pic^0(C)(K)=E(K)$. In particular
\[
                              n=|G|=(q-1)m .
\]

Write $[D]_G$ for the class of a degree-zero divisor. Define
\[
             a(y)=[[y]-[o]]_G,\qquad
             D_0=H+\divi s,\qquad c=[D_0-6[o]]_G .
\]
The map $a$ is injective already after ordinary projection.
Changing $o$ changes the target by an element of $6G$.

\begin{prop}\label{prop:law}
Every ordering of an edge of $\HH_P$ satisfies
\begin{equation}\label{eq:sum}
                            a(y_1)+\cdots+a(y_6)=c .
\end{equation}
All but $O(q^3)$ ordered solutions in $U(K)^6$ are orderings of
edges, each cut out by a unique fourth row.
\end{prop}

\begin{proof}
Let $D=\sum[y_i]$. Equation~\eqref{eq:sum} says that $D-D_0=\divi f$
with~\eqref{eq:ray}. The section $sf$ has zero divisor $D$ and
its six leading coefficients are the values of $f$ on $H$.
Thus~\eqref{eq:ray} is precisely~\eqref{eq:cubic}. Conversely
a section cutting out a six-point set gives this function on division
by $s$. By Lemma~\ref{lem:inverse} the exceptions, including repeated
zeros, lie in a proper closed subset of the cubic of dimension at
most three. The repeated-zero locus is proper by the general section
of~\eqref{eq:hyper}. All descriptions have bounded degree in fixed
dimension, so the degree bound for rational points~\cite{LR} gives
$O(q^3)$ exceptional sections, each with at most $6!$ orderings.
A unique recovered row is rational by descent.
\end{proof}

\subsection{Two estimates on the curve}

For $|w|\le1$ on $U(K)$ and a complex character $\xi$ of $G$, put
\[
                   S_w(\xi)=\frac1m\sum_y w(y)\xi(a(y)).
\]
We need cancellation for the unweighted sum and a fourth moment
for arbitrary weights.

\begin{lem}\label{lem:fourier}
For every smooth $P$,
\[
               \max_{\xi\ne1}|S_1(\xi)|\le\frac{6\sqrt q}{m},
             \qquad \sum_{\xi}|S_w(\xi)|^4\le\frac{6n}{m^2}.
\]
\end{lem}

\begin{proof}
The first assertion is the character bound for the Abel map into
a generalized Jacobian. We include the argument to specify the
uniformity, following the framework of~\cite[\S\S3--4]{FFKW}.
The full ray group $A=J_H(K)$ results from requiring the values at
all six points of $H$ to equal one common scalar in $K^*$. A class is a line bundle with
trivialization along $H$, up to isomorphism. The kernel over the
ordinary group is $(L^*\times L^*)/K^*$, by recording the two
boundary values up to common scalar. This description agrees with
rational divisors away from $H$ by approximation. Every character
of $G$ pulls back to $A$.

For a character $\psi$ of $A$ form the series whose coefficient in
degree $r$ is
\[
           \sum_D \psi([D-r[o]]_A),
\]
summing over all effective rational divisors of degree $r$ on $U$.
Call it $L_\psi(T)$. For $r\ge7$ every class occurs equally often.
In fact in an ordinary line bundle of degree $r$ the evaluation map
on $H$ is onto, since the kernel bundle has positive degree.
Each prescribed pair of nonzero boundary values has $q^{r-6}$ lifts,
with sections and values taken up to simultaneous scalar. Thus a
nontrivial character gives a polynomial of degree at most six.

Pull the Lang cover $z\mapsto F(z)-z$ of $J_H$ back to $U$ by
$y\mapsto[[y]-[o]]_A$, using the corresponding map of varieties.
It is finite \'etale with group $A$. At a closed point $R$ of degree
$r$, Frobenius over its residue field acts on a fibre by translation
by $[R-r[o]]_A$, on adding all conjugates. The Euler products
therefore give the zeta function of the cover as $\prod_\psi L_\psi$.
The trivial factor is the zeta function of $U$. The Weil theorem
applied to the smooth projective components shows that all reciprocal
zeros of the cover have modulus $\sqrt q$ or $1$, also if components
are permuted by Frobenius. Deleting points adds only roots of unity.
No zero of a nontrivial factor can cancel the simple pole at $1/q$,
since the cover itself has a pole there. Thus every reciprocal root
of every nontrivial factor has modulus at most $\sqrt q$. The linear
coefficient gives the first assertion.

For the second assertion we use the symmetric Sidon argument for
a curve with two marked points~\cite[Theorem~1]{FFK}. Suppose
$a(y_1)+a(y_2)=a(y_3)+a(y_4)$. A function with divisor
$[y_1]+[y_2]-[y_3]-[y_4]$ satisfies~\eqref{eq:ray}. Its norm to
$B$ has divisor the difference of the two projected pairs and takes
equal nonzero values at $b,b'$. If it is nonconstant, it has degree
at most two, hence exactly two. There is then no cancellation and
both projected pairs have sum $b+b'$ by linear equivalence of the
fibres.

This is impossible. If $\pi y+\pi y'=b+b'$ for two rational columns,
then $y+y'-d\in\langle h\rangle$. Applying $F-1$ gives $-2h=0$
by~\eqref{eq:coset}, a contradiction. Thus the norm is constant
and the two projected multisets agree. For a given sum there are at
most two orders of its projected pair, then three choices of the
first lift. The ordinary elliptic sum determines the last lift.
Hence at most six ordered pairs give each sum. Character orthogonality
now bounds the fourth moment by $6nm^2/m^4$.
\end{proof}

\begin{cor}[Five tests]\label{cor:five}
For arbitrary functions $|w_i|\le1$ on $U(K)$,
\[
  q^{-4}\sum_{(y_1,\ldots,y_6)}
                  \prod_{i=1}^5w_i(y_i)
             =\prod_{i=1}^5\EE_{y\in U(K)}w_i(y)+O(q^{-1/2}),
\]
where the sum is over all orderings of all edges of $\HH_P$.
\end{cor}

\begin{proof}
By Proposition~\ref{prop:law} the unnormalized sum equals
\[
   \frac{m^6}{n}\sum_\xi \overline{\xi(c)}S_1(\xi)
                      \prod_{i=1}^5 S_{w_i}(\xi)+O(q^3).
\]
On the nontrivial characters use the first bound of
Lemma~\ref{lem:fourier} for the untested point and H\"older's
inequality with exponent four for any four other factors.
The remaining factor has modulus at most one and
$m^6/n=q^4+O(q^{7/2})$.
\end{proof}

\section{How many points can avoid an edge?}\label{sec:add}

Let $e$ be the exponent of $G$ and let $p$ be its least prime divisor
congruent to five modulo six. Set $1/p=0$ if there is no such divisor.
For a group write $jG$ for the image of multiplication by $j$.
For a set $A$ write $jA$ for its $j$-fold sumset, allowing repetitions.
Read the cases below from the top, stopping at the first one that applies.
\begin{equation}\label{eq:delta}
 \delta(G,c)=
 \begin{cases}
  1/2 & c\notin 2G,\\
  1/3 & c\notin 3G,\\
  1/4 & 4\mid e,\\
  (1+1/p)/6 & \text{otherwise}.
 \end{cases}
\end{equation}

\begin{thm}\label{thm:independent}
Uniformly for all smooth triples,
\[
                       \alpha(\HH_P)=(\delta(G,c)+o(1))m .
\]
For each fixed $\eta>0$ and all $q\ge q_0(\eta)$, every set of at
least $(\delta(G,c)+\eta)m$ vertices contains $\gg_\eta q^4$ edges.
\end{thm}

\subsection{The finite group calculation}

We first show that for any finite abelian group
\begin{equation}\label{eq:finite}
                c\notin6A \quad\Longrightarrow\quad
                |A|\le\delta(G,c)|G|.
\end{equation}
Suppose $A$ is nonempty. Factor out the stabilizer of $6A$,
writing $D$ for the quotient and $d_1$ for its order. Let $S$ be
the image of $A$, $k=|S|$ and $c'$ the projected target. Every $jS$
for $1\le j\le6$ is aperiodic, since a period would persist in $6S$.
Kneser's theorem~\cite{DeV} gives
\begin{equation}\label{eq:kneser}
 |A|/|G|\le k/d_1,\qquad |jS|\ge jk-j+1,\qquad 6k\le d_1+4 .
\end{equation}
Disjointness of $3S$ and $c'-3S$ gives the first bound $1/2$.
When $c\in2G$, the quotient of order two is impossible and
\eqref{eq:kneser} gives $k/d_1\le1/3$ for $d_1\ge3$, using integrality.

Suppose now that $c\in 2G\cap3G=6G$. Translate so that $0\notin6S$.
Then $3S$ and $-3S$ are disjoint and avoid the two-torsion $D[2]$.
Thus
\begin{equation}\label{eq:tors}
                            6k\le d_1+4-|D[2]|.
\end{equation}
For $d_1\equiv0,1,2\pmod6$ this implies $k/d_1\le1/6$.
For $d_1\equiv4\pmod6$ a larger ratio requires $|D[2]|=2$,
so the Sylow two-subgroup is cyclic. Now $6k\le d_1+2$.
If $4\mid d_1$, then $4\mid e$ and $k/d_1\le1/4$.
Otherwise $d_1/2\equiv5\pmod6$ has a prime factor congruent to five
modulo six, so $p\le d_1/2$. For $d_1\equiv5\pmod6$ we likewise
have $p\le d_1$ and $6k\le d_1+1$. These are the required bounds.

The only remaining possibility above $1/6$ is $d_1\equiv3\pmod6$
and $k=(d_1+3)/6$. Then $3S$ has size $(d_1-1)/2$ and contains
one member of each pair $\{x,-x\}$ with $x\ne0$.

\begin{lem}\label{lem:skew}
This last possibility cannot occur.
\end{lem}

\begin{proof}
We induct on $d_1$. For $d_1=3$, $3S$ contains zero. Otherwise
$k\ge2$ and equality holds throughout
\[
                       |3S|\ge |2S|+|S|-1\ge3k-2 .
\]
Kemperman's theorem applied to $2S,S$, in the form of
Lev~\cite[Theorem~1]{Lev}, makes $3S$ either an arithmetic progression
or a union of full cosets of a nonzero proper subgroup and one partial
coset. Here $3S$ is aperiodic even from its size alone.

If it is a progression, its difference generates $D$ because the
size exceeds $d_1/3$. In coordinates using that generator it is an
interval missing zero. It contains exactly one residue from each nonzero opposite pair, so it cannot straddle the two middle residues,
which are opposite. Changing sign gives $3S=[1,(d_1-1)/2]$.
Write $1=x+y+z$ with $x,y,z\in S$. The two residues $1\pm(x-y)$
both belong to the interval. Their integer representatives sum to
two, since the sum is two modulo $d_1$ and is at most $d_1-1$.
Both are one. Thus $x=y$ and likewise $y=z$, impossible since
$3x=1$.

In the coset case let $J$ be the subgroup, of order $h_1$ and
index $r$. The partial coset must be $J$ itself since $3S$ meets
it in $(h_1-1)/2$ points. The image of $3S$ in $D/J$ has size
$(r+1)/2$, hence is aperiodic. If $S$ meets $s_1$ cosets,
the size of $S$ and Kneser's theorem in $D/J$ give
\[
                    r/6<s_1\le(r+5)/6 .
\]
There are $s_1 h_1-(rh_1+3)/6$ missing elements in these cosets.
For $r\equiv3,5\pmod6$ this is less than $h_1/2$. Then any two
occupied fibres sum to an entire coset, including a fibre added
to itself. This contradicts the partial coset.

For $r\equiv1\pmod6$ the deficit is $(5h_1-3)/6<h_1$.
Distinct occupied fibres sum to an entire coset. Hence a
representation of an element in $3S\cap J$ must use the same coset
three times. That coset is $J$, as $3\nmid r$. Now $h_1\equiv3\pmod6$
and $S_0=S\cap J$ has size at least $(h_1+3)/6$, with
$3S_0=3S\cap J$. Its size $(h_1-1)/2$ is coprime to $h_1$, so
$3S_0$ is aperiodic. Kneser's theorem forces equality in the size
bound for $S_0$, contradicting induction.
\end{proof}

This proves~\eqref{eq:finite}.

\subsection{From the curve to the finite group}

\begin{lem}\label{lem:transfer}
Fix a positive integer $r$. Suppose that along a sequence $q\to\infty$
each of $Y_1,\ldots,Y_r\subseteq U(K)$ contains $o(q^4)$ edges.
There exist $A_1,\ldots,A_r\subseteq G$ with $c\notin6A_i$ and
\[
                          |A_i|/n\ge |Y_i|/m-o(1).
\]
If the $Y_i$ partition $U(K)$, the $A_i$ can be taken to cover
all but $o(n)$ elements of $G$.
\end{lem}

\begin{proof}
Use normalized averages on $G$ for convolution and Fourier transform,
with $\widehat f(\xi)=\EE_x f(x)\xi(x)$. Put
\[
 F_i=(n/m)\mathbf1_{a(Y_i)},\qquad \nu=(n/m)\mathbf1_{a(U(K))}.
\]
By Lemma~\ref{lem:fourier},
$\widehat\nu(1)=1$, $\max_{\xi\ne1}|\widehat\nu(\xi)|=O(q^{-1/2})$
and $\sum_\xi|\widehat F_i(\xi)|^4=O(1)$.
Proposition~\ref{prop:law} gives
\[
        F_i^{*6}(c)=\frac{n}{m^6}
          \#\{(y_1,\ldots,y_6)\in Y_i^6:\ \sum_j a(y_j)=c\}=o(1).
\]

We detail the common smoothing step, following the Bohr set method
in~\cite[\S2]{Pr}. Take every character with
$|\widehat F_i(\xi)|\ge\epsilon$ for some $i$. There are
$O(r\epsilon^{-4})$ of them. On a set $B_0$ of density bounded
below in terms of $r,\epsilon$ they all satisfy $|1-\xi(x)|\le\epsilon$.
Indeed partition their values into arcs of diameter $\epsilon$,
take the largest joint cell and translate one point of it to zero.
Let $\beta=(n/|B_0|)\mathbf1_{B_0}$ and $\widetilde\beta(x)=\beta(-x)$.
With $f_i=F_i*\beta*\widetilde\beta$, Parseval and Fourier inversion
give
\[
 0\le f_i\le\nu*\beta*\widetilde\beta
             =1+O(q^{-1/2}n/|B_0|),\qquad
 \|\widehat f_i-\widehat F_i\|_\infty\le2\epsilon .
\]
For the second bound use the multiplier $|\widehat\beta|^2$ and
$\|\widehat F_i\|_\infty\le1$. Telescoping sixth powers and using
the fourth moments gives $|f_i^{*6}(c)-F_i^{*6}(c)|=O(\epsilon)$.

Take $\epsilon$ tending to zero sufficiently slowly that
$f_i\le1+o(1)$. A positive threshold $\lambda$ tending to zero
slowly enough ensures $f_i^{*6}(c)=o(\lambda^6)$ for all $i$.
Then $\{f_i\ge\lambda\}$ has density at least
$\EE f_i-o(1)=|Y_i|/m-o(1)$ and contains $o(n^5)$ ordered solutions.
In the partition case $\sum_i f_i=\nu*\beta*\widetilde\beta=1+o(1)$
uniformly, so these sets cover the group. Apply the removal lemma
for one equation in finite groups~\cite[Theorem~2]{KSV} to six
copies of each set. Intersecting the six resulting subsets deletes
$o(n)$ elements from that set and excludes every solution, including
those with repetitions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:independent}]
The upper bound and supersaturation follow by applying
Lemma~\ref{lem:transfer} to a contrary sequence and using
\eqref{eq:finite}. For the lower bound take inverse images of
intervals under $a$ followed by a cyclic quotient of $G$. An interval
of length $l$ in a quotient of order $D$ receives a fraction
\[
                        l/D+O((1+\log D)/\sqrt q)
\]
of the points by Lemma~\ref{lem:fourier}. Indeed its normalized
Fourier coefficients have sum of moduli $O(1+\log D)$ by the
geometric series formula. All our moduli are $O(q^2)$.

If $c\notin2G$ or $c\notin3G$, there is a quotient of the
corresponding prime order in which $c$ is nonzero. Take a single
residue. For $4\mid e$ use a quotient of order four and a residue
whose sixfold multiple differs from the target. For the prime
$p\equiv5\pmod6$ use a quotient of order $p$ and an interval of
length $(p+1)/6$. Its sixfold sum has $p-4$ residues, and a translate
can miss any target because $6$ is invertible modulo $p$.

Finally $e\ge q-1$ by~\eqref{eq:ext}. In a cyclic quotient of order
$e$ take an interval of length $\lfloor e/6\rfloor-1$. Its sixfold
sum leaves at least six consecutive residues, so shifting the start
of the interval can place the gap at any target, even when
$6$ is not invertible. Proposition~\ref{prop:law} makes every
constructed set independent.
\end{proof}

\subsection{Why four and five colours are missing}

In either of the first two cases of~\eqref{eq:delta} colour by
the corresponding prime quotient. Every edge meets more than one
colour, and in the binary case each colour an odd number of times.
Lemma~\ref{lem:fourier} gives the class sizes up to $O(\sqrt q)$ and
Theorem~\ref{thm:independent} forces $\gg q^4$ monochromatic edges
with fewer colours, for large $q$.

Suppose $c\in6G$. If there were five-colourings with $o(q^4)$
monochromatic edges along a sequence, Lemma~\ref{lem:transfer}
and translation by a sixth of $-c$ would cover all but $o(n)$ points
of the group by five sets $A_i$ with $0\notin6A_i$.
Such a covering is impossible for any sequence of finite abelian groups.
In fact if we have at most five sets, the largest $A$ has density
at least $1/5-o(1)$. By~\eqref{eq:kneser} the stabilizer of $6A$
has bounded index, since $k/d_1\ge1/5-o(1)$ and $6k\le d_1+4$.
This subgroup misses $A$ entirely, or $6A$ would contain zero.
Restricting the covering to the subgroup loses only a vanishing
relative proportion and uses one fewer set. Iterating down to zero
sets gives a contradiction. This proves the lower bound even for
five colours.

\section{Reading the divisibilities on the split curve}\label{sec:test}

The group in~\eqref{eq:ext} has a multiplicative kernel.
Divisibility of the ordinary elliptic sum is therefore only a
necessary test at first sight. We show that for both two and
three the test is exact.

\begin{prop}\label{prop:two}
The target $c$ belongs to $2G$ exactly when $d\in2E(K)$,
equivalently when~\eqref{eq:quartic} has a root in $K$.
\end{prop}

\begin{proof}
The ordinary image of $c$ is $3d-6o$. Since $3o\in E(K)$
by~\eqref{eq:coset}, divisibility by two implies $d\in2E(K)$.
A half of $d$ on the split curve is a fixed point of the transposition
exchanging the last two coordinates. No boundary point is fixed.
Writing the point as $(u/z^2,z,z)$ gives~\eqref{eq:quartic},
and every root gives such a point since $z=0,1$ are impossible.

For the converse take the orbit of this point under $\sigma$.
The sum $D$ of its three points as a divisor is rational on $C$.
They are distinct since $P$ is smooth. The section
$s-(u/z^2+2z)$ has zero divisor $2D$, since the unordered triple
of coordinates is prescribed by $s,u,v$, the multiplicities in the
orbit are equal and the degree is six. Its ratio to $s$ is one at
all boundary points. Thus $c=2[D-3[o]]_G$.
\end{proof}

\begin{prop}\label{prop:three}
We have $c\in3G$ exactly when there is a $t\in E(\overline K)$ with
\begin{equation}\label{eq:third}
                           3t=0,\qquad (F-1)t=h .
\end{equation}
This occurs exactly when $q\equiv1\pmod3$ and the full three-torsion
of $E$ is not rational over $K$.
\end{prop}

\begin{proof}
A third of the target in the ordinary group corresponds to a
rational degree-two class $D$ on $C$ with $3D\sim H$, by adding
$2[o]$. Its elliptic sum on $E$ has to be $d+t$ with $3t=0$.
On a degree-two sum $z$ twisted Frobenius acts by $F(z)+2h$.
This gives~\eqref{eq:third}. Conversely such a sum determines a
rational degree-two class on $C$. It has an effective rational
representative $D$ by the base point and Riemann--Roch. It misses
$H$ since both boundary places have degree three.

Choose a function $f$ on $C$ over $K$ with $\divi f=3D-H$.
Regard $M=f(f\circ\sigma)(f\circ\sigma^2)$ on the split curve $E$.
It is rational over $K$, being invariant under the twisted field
action and under $\sigma$. We have
\[
           \divi M=3J,\qquad J=D+\sigma D+\sigma^2D-H.
\]
The divisor $J$ is rational on $E$ and principal. Indeed translation
changes the sums of the two shifted copies of $D$ by $2h$ and $4h$,
whose sum is zero. Thus $J\sim3D-H\sim0$.
Choose $g$ over $K$ on $E$ with divisor $J$, so $M=\lambda g^3$
for some $\lambda\in K^*$.

The obstruction to lifting the given third is the class modulo cubes
of the ratio in~\eqref{eq:ray} for $f/s$. This is because
$3(D-2[o])-(D_0-6[o])=\divi(f/s)$ and changing the lift adds a
kernel element. The ratio is
\[
               \frac{(M/s^3)(O)}{(M/s^3)(d)}
                 =\left(\frac{(g/s)(O)}{(g/s)(d)}\right)^3 .
\]
Both evaluations on the right are finite and nonzero at rational
points of the split curve. The ratio is a cube in $K^*$, as required.

In characteristic three the geometric three-torsion consists only
of the multiples of $h$, so~\eqref{eq:third} is impossible.
Otherwise, in a basis of the three-torsion starting with $h$,
Frobenius is upper triangular with diagonal $1,q\bmod3$ by the
Weil pairing. The image of $F-1$ contains $h$ exactly when
$q\equiv1\pmod3$ and the upper-right entry is nonzero.
\end{proof}

\subsection{Colouring with angles}

Assume $c\in6G$. Write $d=2w$ with $w\in E(K)$ and fix $t$ as in
\eqref{eq:third}. The map
\[
                           y\longmapsto y-w+t
\]
is a bijection from $C(K)$ to $E(K)$ by~\eqref{eq:coset}.
For each edge the six images add to zero since the original sum
was $3d=6w$. Write $E(K)\simeq\Z/M\Z\times\Z/k\Z$ with $k\mid M$.
We have $kM=m$, $k\le\sqrt m$ and $k\mid q-1$ by the Weil pairing
(the characteristic cannot divide $k$ since rational torsion in
that characteristic has rank at most one).

Use the first coordinate as an angle in $\mathbb R/\Z$, dividing
it by $M$. The six equal open arcs between the endpoints $j/6$,
$0\le j<6$, are independent. Even in a closed arc a zero-sum
sextuple must lie entirely at one endpoint, because the sum of
six representatives in $[j/6,(j+1)/6]$ is between the consecutive
integers $j,j+1$. Deleting the at most $6k$ endpoint vertices
therefore suffices for six colours. In fact if $k\le10$ split each
endpoint fibre between the adjacent colours with at most five
vertices in each part.

For a uniform bound with no deletion, give the first-coordinate
open arcs colours $0,\ldots,5$ in order. In each remaining fibre
at $j/6$ use the second coordinate, divided by $k$, as another
angle. Give the first two open arcs of that angle colours $j-1,j$
modulo six. Give the other four arcs four fresh colours in order,
the same four in every fibre. At any second-coordinate endpoint
there remain at most six vertices across all fibres, by joint
injectivity. Assign at most three to the preceding arc and at most
three to the following arc, using their own fibre's labels.

A monochromatic edge in an original colour would have to lie at a
single first-coordinate endpoint. Within that fibre it lies in one
closed second-coordinate arc. An edge in a new colour lies in one
such arc from the outset. Thus all six vertices must coincide at
one second-coordinate endpoint, where at most three received the
given arc's colour, in the fixed fibre or globally for a new colour.
This proves the chromatic and deletion bounds of
Theorem~\ref{thm:colour}. The rigidity of every proper
two-colouring follows in Section~\ref{sec:exact}.

\section{How often each colour count occurs}\label{sec:freq}

We separate two parameters that play different roles. The elliptic
curve with its translation decides divisibility by three. Moving $d$
then decides divisibility by two and lets us bound the failures of
the six-colouring.

\subsection{Counting pointed curves}

\begin{lem}\label{lem:models}
Smooth parameter pairs $(u,v)$ are in bijection with $K$-isomorphism
classes of triples $(E,h,d)$, with $E$ an elliptic curve over $K$,
$h\in E(K)$ of exact order three and $d\in E(K)\setminus\langle h\rangle$.
\end{lem}

\begin{proof}
We already associated such data to a smooth pair. To reconstruct
$x_0$ use the degree-two pencil with poles $O,d$. Prescribe its
values zero and one at $h,-h$ in the order specified by our
convention for $\sigma$. These points and $O$ lie in different fibres
because the involution is $z\mapsto d-z$ and $d\notin\langle h\rangle$.
Translation gives $x_1,x_2$. The three translates of either zero
fibre of $x_0$ or $1-x_0$ cover the boundary, just like the poles.
Thus both products in~\eqref{eq:split} are nonzero constants.

The image in $(\PP^1)^3$ is birational to $E$, since two coordinates
have distinct deck involutions and each has degree two. The first
product hypersurface is irreducible, as seen on the torus with no
boundary component, and the second does not contain it. Their
complete intersection is pure of dimension one, of degree two under
each projection. The image already exhausts these degrees, including
multiplicity, since every curve component has positive degree in
some projection. There are no embedded components. Adjunction gives
arithmetic genus one and the normalization has genus one, so the
curve is smooth. The reconstructed coordinates recover the marked
data. They also show that an automorphism of the triple is trivial.
\end{proof}

Put $h$ at $(0,0)$ with tangent $y=0$ in Weierstrass coordinates.
The point is a flex, so the equation becomes
$y^2+a_1xy+a_3y=x^3$, with $a_3\ne0$.
Changes preserving this marked point, the origin at infinity and
the tangent are scalings. This is the usual model for a rational
point of order three~\cite{MW}. The argument by triple contact also
applies in characteristics two and three. For $a_1=0$ there are
at most three scaling classes. Otherwise the pointed curve has a
unique model
\begin{equation}\label{eq:tate}
                      y^2+xy+\lambda y=x^3,
           \qquad \lambda\ne0,\quad 27\lambda\ne1 ,
\end{equation}
by scaling to $a_1=1$. The exclusions are precisely nonsmooth
parameters, by the discriminant $\lambda^3(1-27\lambda)$.
There are no remaining automorphisms of the pointed model.
Each such $\lambda$ thus has $|E(K)|-3=q+O(\sqrt q)$ choices of $d$.
The omitted models account for $O(q)$ pairs.

For a fixed $(E,h)$ the fraction of admissible $d$ in $2E(K)$
is $1/|E(K)[2]|+O(1/q)$. In characteristic two there is exactly
one nonidentity rational point of order two in~\eqref{eq:tate},
at $x=\lambda$. In odd characteristic complete the square to give
$Y^2=x^3+(x+\lambda)^2/4$. The nonidentity rational two-torsion points
are parametrized without repetition by
\[
               x=-z^2,\qquad \lambda=z^2(1+2z).
\]
Indeed $z=-(x+\lambda)/(2x)$. Omit the $O(1)$ values of $z$ with
$\lambda=0$ or $27\lambda=1$. After dividing $4x^3+(x+\lambda)^2$
by $x+z^2$, the remaining quadratic in $x$ has discriminant
$(1+2z)^2B(z)$, where $B(z)=(1+2z)(1-6z)$. The polynomial $B$ has distinct
roots in characteristic at least five, and is linear in characteristic
three. Consequently half the $z$ give a nonsquare and half a square
up to $O(\sqrt q)$ in the counts. The first case counts each
$\lambda$ with one nonzero rational two-torsion point once, the second
each $\lambda$ with three such points three times. The proportions
of $\lambda$ with one, three and zero such points are therefore
$1/2,1/6,1/3$ up to $O(q^{-1/2})$. Weighting by the fraction of
choices of $d$ gives
\[
                    \tfrac12\cdot\tfrac12+
                    \tfrac16\cdot\tfrac14+\tfrac13=\tfrac58 .
\]
This proves $\Pr(c\in2G)=s_q+O(q^{-1/2})$.

\subsection{The three-torsion test}

Suppose $q\equiv1\pmod3$, the only case left by
Proposition~\ref{prop:three}. Apart from $\pm h$, the three pairs
of opposite points of order three have $x$-coordinates satisfying
\[
                        3x^3+x^2+3\lambda x+3\lambda^2=0 .
\]
This follows from the third division polynomial, or by imposing
triple contact at the point. Since Frobenius on three-torsion is
unipotent, a point fixed up to sign is fixed. A rational root
therefore gives full rational three-torsion. With $z=x/\lambda$
the cubic becomes
\[
          \lambda=-\frac{z^2+3z+3}{3z^3},
             \qquad 1-27\lambda=(1+3/z)^3 .
\]
Conversely a cube root gives such a $z$ since the excluded parameters
rule out zero and one for the cube root. We conclude that $c\in3G$
exactly when $1-27\lambda$ is a noncube in~\eqref{eq:tate}.

This condition selects $2/3+O(1/q)$ of the parameters. In
characteristic two the two-torsion weight is constant. In odd
characteristic substitute $\lambda=z^2(1+2z)$ as above. Now
\[
                       1-27\lambda=(1-6z)(1+3z)^2 .
\]
Its cubic character and the quadratic character of $B(z)$ are
independent up to $O(q^{-1/2})$ in proportions. Indeed write any
nontrivial product as a character of order six evaluated at a
polynomial. With a nontrivial cubic component the multiplicity at
$1-6z=0$ is nonzero modulo three. With only a quadratic component
the simple factors of $B$ suffice. The multiplicative Weil bound
applies in each case. The above two-torsion count, using also the
total number of noncube parameters, therefore gives
\[
                  \Pr(c\in6G)=s_qr_q+O(q^{-1/2}).
\]

\subsection{Moving the poles}

We still have to show that six colours usually suffice when $c\in6G$.
The possible monochromatic edges lie in very few fibres of an angle
map. We can bound their occurrence by varying the poles of $s$ while
keeping all six points still.

\begin{lem}\label{lem:moving}
For fixed $(E,h)$ satisfying~\eqref{eq:third}, fix $t$ and the
first-coordinate character $\theta:E(K)\to\mathbb R/\Z$ of kernel
size $k$. For at most $108k^5$ choices of $w\in E(K)$ with
$d=2w\notin\langle h\rangle$ can a single fibre of
$\theta(y-w+t)$ at an endpoint $j/6$ contain an edge.
\end{lem}

\begin{proof}
Put $z_i=y_i-w$. An ordered edge in such a fibre must satisfy
\[
          (F-1)z_i=-h,\qquad \sum_i z_i=0,\qquad
                        \theta(z_i+t)=j/6 .
\]
For all six endpoints together there are at most $6k^5$ possible
ordered tuples independent of $w$, since the first five points
determine the sixth.

Fix such a tuple of distinct points and put $Z=\sum_i[\pi z_i]$.
There is a function $g$ on $B_{\overline K}$ with divisor
$Z-6[b]$, where $b=\pi O$ is the origin. The elliptic sum of $Z$
is zero. Also $Z$ contains no opposite pair, including self-opposites,
since $z_i+z_j\in\langle h\rangle$ would give $-2h=0$ on applying
$F-1$. In particular $g$ is not invariant under negation.

In the translated coordinates the poles of $s$ are at $\pm a$
for $a=\pi w$, which are distinct since $2w\notin\langle h\rangle$.
The transposition is now negation, so $s$ is even. Let $x$ be an
even degree-two function on $B$ with pole divisor $2[b]$.
For a genuine edge the descended function of~\eqref{eq:hyper}
must be proportional to
\[
                              g/(x-x(a))^3 ,
\]
as both divisors are $Z-3[a]-3[-a]$. The function $(x-x(a))s$
has equal finite nonzero values at $\pm a$. Equation~\eqref{eq:hyper}
therefore forces $g(a)=g(-a)$. The nonzero function $g-g\circ[-1]$
has poles bounded by $6[b]$. This leaves at most six choices of $a$
and at most eighteen of $w$ for each tuple.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fractions}]
Only the case $c\in6G$, hence $q\equiv1\pmod3$, needs the preceding
lemma. For $k\mid q-1$ the number of isomorphism classes of pairs
$(E,h)$ with full rational $k$-torsion is
$O(q/k^3+\sqrt q)$. For $k\ge3$ apply
Howe~\cite[Corollary~3.4(3), equation~(12)]{Howe} at equal levels
$k,k$ with fixed primitive pairing. The count with ordered bases
is $q+O(k^3\sqrt q)$. Each eligible curve contributes
$|\mathrm{SL}_2(\Z/k\Z)|=k^3\prod_{\ell\mid k,\ \ell\ {\rm prime}}
(1-\ell^{-2})$ bases before dividing by automorphisms.
There are at most $24$ automorphisms and at most eight choices of
$h$. For $k=1,2$, use~\eqref{eq:tate} and the at most three
scaling classes with $a_1=0$.

Each pair with smaller invariant factor exactly $k$ gives
$O(\min(k^5,q))$ bad parameters $d$ by Lemma~\ref{lem:moving}.
For the others the half-open arc colouring succeeds. Among
$\asymp q^2$ smooth pairs the exceptional fraction is
\[
   \ll\sum_{k\mid q-1}(k^{-3}+q^{-1/2})\min(k^5/q,1)
      \ll\tau(q-1)(q^{-3/5}+q^{-1/2}),
\]
on splitting at $k=q^{1/5}$. Here $\tau$ counts positive divisors.
The divisor bound and the two divisibility probabilities finish
the proof.
\end{proof}

\section{Prescribing two columns}\label{sec:pin}

Can a large independent set contain a few points outside a single
residue class? To answer this we need to complete an edge through
\emph{any} two prescribed points. The error in
Proposition~\ref{prop:law} is larger than the entire expected count
for such a pair. Instead we split the four remaining points into
two pairs and let the elliptic sum of the first pair vary.

\begin{thm}\label{thm:pin}
For a smooth $P$, fix distinct $x,x'\in C(K)$ and a surjective
homomorphism $\tau:G\to D$ onto
a group of order $d_0$. Put $t=c-a(x)-a(x')$. For $s_i\in D$
with $\sum_{i=1}^4s_i=\tau(t)$, the number of ordered quadruples
$(y_1,\ldots,y_4)$ completing $x,x'$ to an edge and satisfying
$\tau(a(y_i))=s_i$ is
\[
                      q^2/d_0^3+O_{d_0}(q^{3/2}).
\]
The error is uniform in $P,x,x',\tau$ and the $s_i$, even when
$\pi x=\pi x'$.
\end{thm}

In particular each pair belongs to $q^2/24+O(q^{3/2})$ edges.
The factor $24$ forgets the order of the four new points.

\subsection{Two pencils on the quotient curve}

First count solutions of
\begin{equation}\label{eq:four}
                       \sum_{i=1}^4 a(y_i)=t .
\end{equation}
Coincidences cost $O(q)$ by the ordered-pair bound in
Lemma~\ref{lem:fourier}. Choose a repeated point first, leaving
a pair, or prescribe one of the four entries to be $x$ or $x'$
and choose one more entry freely.

Only $O(q)$ more solutions can fail the inverse construction
of Lemma~\ref{lem:inverse}. All six leading coefficients are nonzero
since the zeros avoid $H$. In the exceptional family $a_0=0$
of~\eqref{eq:fourth}, the points $x,x'$ fix two different coordinates
of $r$: distinct rational columns differ in every coordinate.
This leaves at most one free parameter. For $a$ constant, $b$
constant or $a,b$ proportional in the factorization $w_{jk}=a_jb_k$,
the section lies in the span of $1$ and one of the following three
lists, respectively:
\[
                \big((1-x_i)^{-1}\big)_i,\qquad
                \big(x_i^{-1}\big)_i,\qquad (x_i)_i .
\]
Indeed the first two lists come from the complementary products
in~\eqref{eq:split}. In the last case $w_{jk}=w_{kj}$ forces all
quadratic coefficients to be equal, so the quadratic part can be
eliminated using~\eqref{eq:split}. Each span separates $x,x'$.
Vanishing there leaves projective dimension at most one. The
degree bound~\cite{LR} gives the stated error.

Work in the group of the split curve $E$. Put
\[
 T=3d-x-x',\qquad R=\pi T,\qquad U=y_1+y_2,\qquad V=T-U .
\]
By ordinary projection the last two entries must sum to $V$.
There are $m$ choices of $U$ satisfying $(F-1)U=-2h$, forming
the translate $2o+E(K)$. The same relation holds for $V$.
Write $u_0=\pi U$, $v_0=\pi V$. Both are rational on $B$, and
\begin{equation}\label{eq:notdouble}
                              R\ne 2(b+b').
\end{equation}
Otherwise $\pi x+\pi x'=b+b'$, excluded in the proof of
Lemma~\ref{lem:fourier}.

After removing the two prescribed zeros, the bundle downstairs is
\[
          \mathcal L=\OO_B(3[b]+3[b']-[\pi x]-[\pi x']).
\]
Equation~\eqref{eq:hyper} fixes a nonzero ratio of evaluations at
$b,b'$ in this bundle, also when the two removed zeros coincide.
Factor $\mathcal L$ as the tensor product of the degree-two bundles
of sums $u_0,v_0$. In the first pencil take the section with zeros
$[z]+[u_0-z]$. The ratio of its evaluations at $b,b'$ defines a
degree-two map $j_{u_0}:B\to\PP^1$ unless $u_0=b+b'$, when it is
constant off the boundary. Indeed independent evaluations identify
the pencil with the line, and the involution of the pencil is
$z\mapsto u_0-z$. Use the analogous map for $v_0$.

Take rational representatives of these bundles and rational
trivializations at $b,b'$. For some $\kappa\in K^*$, equation
\eqref{eq:four} at fixed $U$ now says
\begin{equation}\label{eq:pairmaps}
                    j_{u_0}(\pi y)=\kappa/j_{v_0}(\pi z),
             \qquad (y_i)=(y,U-y,z,V-z).
\end{equation}
We use only points for which none of the four entries lies in $H$.
The ordinary sum gives linear equivalence upstairs, and the product
of the two evaluation ratios supplies the remaining condition.
At most one map is constant by~\eqref{eq:notdouble}, so there
are $O(q)$ solutions for every $U$.

\subsection{Why the two branch sets separate}

Omit the bounded number of $U$ for which either sum downstairs
equals $2b,2b'$ or $b+b'$. The two maps of~\eqref{eq:pairmaps}
are separable of degree six and unramified over zero and infinity.
A common branch value would give a section of $\mathcal L$ with the
required ratio and divisor $2[z_1]+2[z_2]$, where $2z_1=u_0$ and
$2z_2=v_0$, by the pencil involutions and \'etaleness of $\pi$.
There are at most four possibilities for $w=z_1+z_2$, as $2w=R$.
None equals $b+b'$ by~\eqref{eq:notdouble}. For fixed $w$ the divisor
$[z_1]+[z_2]$ belongs to a pencil with independent evaluations.
Fix an isomorphism of the square of its bundle with $\mathcal L$.
The square of the evaluation ratio is prescribed, giving at most
two sections up to scale, even in characteristic two. Each gives
at most two orders of the zeros, and $u_0$ determines at most three
$U$. We have excluded only $O(1)$ values of $U$ in total.

For every remaining $U$, let $Z_U$ be the fibre product of the
two maps from the twisted curve $C$ over $K$ in~\eqref{eq:pairmaps}. It is smooth since at each point at least one map is \'etale.
The two geometric Galois closures have disjoint branch sets. Their
intersection is unramified everywhere over the projective line,
hence trivial. Thus $Z_U$ is geometrically connected.
Each elliptic cover has different of degree twelve. Pulling each
different back by the other cover multiplies its degree by six,
since that cover is unramified there. Riemann--Hurwitz gives
\[
                  2g(Z_U)-2=-2\cdot36+2\cdot6\cdot12=72 .
\]
The Weil bound gives $q+O(\sqrt q)$ points even after discarding
the boundary. Summing over $U$ proves the unweighted count.

\subsection{Characters on the fibre product}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:pin}]
Pull back four characters of $D$ to characters $\xi_i$ of $G$.
We show that the sum of
\begin{equation}\label{eq:foursum}
                           \prod_{i=1}^4 \xi_i(a(y_i))
\end{equation}
over the solutions of~\eqref{eq:four} is $O_{d_0}(q^{3/2})$
unless all characters agree.

Recall the Lang cover used in Lemma~\ref{lem:fourier}. Here we use
the quotient $J$ of $J_H$ obtained by taking the ratio of the two
triple products of trivializations. This is an extension of $E$
by $\mathbf G_m$. On the geometric torus the character has three
entries $+1$ and three entries $-1$, hence connected kernel.
The description of~\eqref{eq:ext} gives $J(K)=G$. Pullback of the
Lang isogeny of $J$ by the Abel map gives the values of a character
on $a(y)$ as its Frobenius values.

We will use the following local description. At a point of $H_+$
the inertia character is the restriction of $\xi$ to $K^*$, and
at a point of $H_-$ it is the inverse, up to simultaneous reversal.
In fact, as $y$ approaches a boundary point, the canonical section
of $[y]-[o]$ evaluated at that point has a simple zero. Its values
at the other boundary points remain units. Relative to a regular
lift of the ordinary Abel map, the toric coordinate thus has order
$1$ or $-1$. Over the strict henselian local ring lift the ordinary
map first through the ordinary \'etale Lang isogeny, then to $J$,
which is possible since a multiplicative torsor over a local ring
is trivial. Dividing by the Lang image of this regular lift leaves
the toric equation $z^{q-1}=u$ with $u$ of order $1$ or $-1$.
This proves the local description. All ramification is tame.
Characters trivial on $K^*$ factor through $E(K)$. Their covers,
after quotienting by the character kernel, are geometrically
connected \'etale isogeny covers under the ordinary Abel
isomorphism based at $o$, since the ordinary Lang isogeny has
connected source.

On a good $Z_U$ take the product character pulled back along
$y,U-y,z,V-z$. If this character is geometrically nontrivial,
the sum of~\eqref{eq:foursum} on this curve away from the boundary
is $O_{d_0}(\sqrt q)$. Here are details of the character bound.
Push the product torsor out to the cyclic image, of order at most
$d_0$. Even if the characteristic divides $d_0$, inertia factors
through $K^*$ and hence has order prime to the characteristic.
The completion has components of bounded genus by tame
ramification over a bounded set and Riemann--Hurwitz. Count fixed
points of Frobenius composed with each deck translation. Each
geometric component preserved by the composition contributes
$q+O_{d_0}(\sqrt q)$ by the Weil bound for its twist, and the
others contribute nothing off the boundary. For each component
the translations giving such a composition form a coset of the
geometric image. Their character sum vanishes, so weighting the
fixed-point counts by the character cancels the main terms. Dividing by the deck group order recovers
the desired sum, using inverse translations if necessary.

Over zero in~\eqref{eq:pairmaps}, one of the first pair lies in
$H_+$ and one of the second pair in $H_-$. The other two points
are off the boundary. All four choices occur with simple local
parameters by the exclusions on $U$. Geometric triviality
therefore requires
\[
                     \xi_1|_{K^*}=\cdots=\xi_4|_{K^*}.
\]
If these restrictions differ, summing the character bound over
$U$ proves the claim.

Otherwise divide all four characters by $\xi_4$, at the cost of
the constant $\xi_4(t)$. The resulting ordinary characters are
$\eta_i$, with $\eta_4=1$. For fixed $U$ the variable factors are
$\eta_1/\eta_2$ at $y-o$ and $\eta_3$ at $z-o$. If either character
is nontrivial, compose their connected isogeny covers with the two
maps to the line. The branch loci remain disjoint, so the fibre
product of the covers is geometrically connected. Over $Z_U$ it
realizes the full product of the two deck groups, giving geometric
nontriviality and the same cancellation.

There remains the case $\eta_1=\eta_2=\eta$ and $\eta_3=\eta_4=1$.
The weight after division is $\eta(U-2o)$. For $\eta\ne1$ the
main terms $q\eta(U-2o)$ sum to $O(q)$ by orthogonality, since
only $O(1)$ values of $U$ were excluded. The errors sum to
$O(q^{3/2})$. The excluded values contribute $O(q)$ throughout.

Finally expand the four residue indicators by orthogonality on $D$.
When the four characters agree, their product in~\eqref{eq:foursum}
equals the common character at $t$. The residue factors cancel
this value by compatibility. Thus the $d_0$ equal-character terms
give the unweighted count divided by $d_0^3$, as required.
\end{proof}

\section{Exact maxima and the optimal colourings}\label{sec:exact}

For a surjective homomorphism $\tau:G\to\Z/l\Z$ write
$C_r(\tau)=\{y\in C(K):\tau(a(y))=r\}$. Call the class admissible if
\[
                         \Delta=\tau(c)-6r\ne0 .
\]
Let $M_l$ be the largest size of an admissible class as $\tau,r$
vary. Every class has size $m/l+O_l(\sqrt q)$ by
Lemma~\ref{lem:fourier}.

\begin{thm}\label{thm:exact}
For every smooth $P$ and all sufficiently large $q$ the first three cases
of~\eqref{eq:delta} have the following exact answers. The last
column gives the offsets from $r$ of the points added to a largest
admissible class.
\[
\begin{array}{c|c|c|c}
  \text{condition}&l&\alpha(\HH_P)&\text{offsets}\\ \hline
  c\notin2G&2&M_2=m/2&\text{none}\\
  c\in2G,\ c\notin3G&3&M_3+1&-\Delta\\
  c\in6G,\ 4\mid e&4&M_4+2&-1,\ 1
\end{array}
\]
Every maximum set arises this way. Each added point can be chosen
arbitrarily in the indicated class.
\end{thm}

\begin{proof}
Every row of the table gives independent sets by~\eqref{eq:sum}.
No subset of the added offsets sums to $\Delta$. In the last row
$\Delta=2$, since the projected target is even.

Take a sequence of independent sets $Y$ with $|Y|/m=1/l+o(1)$
in one fixed row of the table, with $q\to\infty$. This includes
all maximum sets by Theorem~\ref{thm:independent}. Our first aim
is to locate one class containing almost all of $Y$.
In the proof of Lemma~\ref{lem:transfer} the smoothed function
$f$ has mean $1/l+o(1)$, lies between zero and $1+o(1)$, and has
mass $o(1)$ outside the resulting set $A$. Indeed the discarded
points are below a vanishing threshold or belong to the $o(n)$
deletions in the removal step.

Factor out the stabilizer of $6A$ as before. In the notation
of~\eqref{eq:kneser}, $k/d_1\ge1/l-o(1)$, so $d_1$ is bounded.
The image of $A$ avoids the projected target in its sixfold sum.
Applying~\eqref{eq:finite} in the quotient gives $k/d_1\le1/l$,
since divisibility passes to quotients. Thus $k/d_1=1/l$ eventually.
For $l=2,3$ the inequality $6k\le d_1+4$ forces $k=1$.
For $l=4$ the quotient has even order, so~\eqref{eq:tors} gives
$6k\le d_1+2$ and again $k=1$. The quotient in this case must be
cyclic, as in an elementary group of order four every sixfold
multiple equals the projected target zero. Thus $A$ lies in an
admissible coset $\tau^{-1}(r)$ of index $l$.

Consequently $f$ differs from the indicator of that coset by $o(1)$
in normalized $L^1$. Put $F=(n/m)\mathbf1_{a(Y)}$.
Since $\|\widehat f-\widehat F\|_\infty=o(1)$, testing the $l$
characters of this quotient gives
\[
         |Y\cap C_r(\tau)|/m
            =\EE_x F(x)\mathbf1_{\tau(x)=r}=1/l+o(1).
\]
In particular only $o(q)$ points are missing from the full class.

One point of $Y$ of offset $\Delta$ has $\gg q^3$ ordered
completions inside the full class, by summing Theorem~\ref{thm:pin}
over a second point in the class. Each missing point spoils only
$O(q^2)$ of these. Likewise two distinct points of $Y$ with
offsets summing to $\Delta$ have $\gg q^2$ completions in the
class. A missing point spoils only $O(q)$, by choosing one
further entry and using the ordered-pair bound. Both possibilities
contradict independence.

For $l=2$ this leaves no extra point. For $l=3$ at most one
point of offset $-\Delta$ remains possible since $-2\Delta=\Delta$.
For $l=4$ each odd offset can be used at most once. Thus even an independent
set of size $m/l+o(q)$ is contained in an admissible class with
the listed additions. A maximum set must fill a largest such
class and use every allowed addition.

Finally, a sign character nontrivial on $K^*$ would require odd
characteristic. By the local calculation in Section~\ref{sec:pin}
its double cover over $K$ would ramify precisely over $H$.
Writing the quadratic extension as $K(C)(\sqrt{g})$, the valuations
of $g$ are odd exactly on $H$. Thus $H$ is twice a rational divisor
class. Since $D_0\sim H$, the ordinary image of $c$ would be
divisible by two, implying $c\in2G$ by Proposition~\ref{prop:two}
and its proof. In the first case all sign characters therefore
factor through $E(K)$, and the ordinary Abel map is a bijection
on rational points. This gives $M_2=m/2$. The same bijection gives
$M_3=m/3$ when $q\not\equiv1\pmod3$, since then $K^*$ has no character
of order three. This also proves Corollary~\ref{cor:exactintro}.
\end{proof}

\begin{cor}\label{cor:rigid}
For all sufficiently large $q$ and every smooth $P$ with $\chi(\HH_P)=l\in\{2,3\}$,
every proper $l$-colouring is obtained as follows, up to relabelling.
Choose a homomorphism $\tau:G\to\Z/l\Z$ with $\gamma=\tau(c)\ne0$ and colour
each point by its residue. For $l=3$ one may move at most one
point of each residue $r$ to colour $r+\gamma$, independently
for the three residues.
\end{cor}

\begin{proof}
In the binary case both classes must attain equality. Either one
determines the other. In the ternary case every colour class has
size $m/3+O(\sqrt q)$ by Theorem~\ref{thm:exact} applied to all
three classes. The proof shows that each differs by $o(q)$ points
from a residue class, with at most one extra point. Two different
kernels would give a surjection onto $(\Z/3\Z)^2$, so the two
residue classes would intersect in $m/9+O(\sqrt q)$ points by
Lemma~\ref{lem:fourier}, contradicting disjointness. Hence all
three use one quotient, with three distinct principal residues.
A class of residue $r$ can receive at most one point, of residue
$r-\gamma$. This proves necessity. Conversely six distinct points
receiving the same colour have residue sum zero or $-\gamma$ in
the ternary case, and zero in the binary case. They cannot form
an edge by~\eqref{eq:sum}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:colour}]
In the binary case Theorem~\ref{thm:exact} bounds both classes by
$m/2$, so each has size $m/2$. By Corollary~\ref{cor:rigid} they
are the two fibres of a homomorphism with $\tau(c)=1$.
Applying $\tau$ to~\eqref{eq:sum} shows that each edge has an odd
number of points in the nonzero class, hence also in the other class.
\end{proof}

\section{Questions}

Do six colours suffice for every smooth triple? A counterexample
for large $q$ would require the smaller invariant factor of $E(K)$
to exceed ten. The moving-pole
argument controls the frequency of such failures without deciding
whether any occur.

There is a second question about compatibility between triples.
For a single triple the colourings depend on that triple's divisor
group. A selection of edges in the original graph gives interdependent
subsets of many such curves. Understanding the restrictions imposed
by this dependence would be a step towards determining how many
edges can be retained while avoiding every four by four grid.

\paragraph{Assistance and checks.}
AI assisted with the mathematical exploration, verification and
preparation of this manuscript. The proofs of the theorems are
independent of computation. The accompanying checks include the
examples over $\F_{19}$ and $\F_{67}$ and finite tests of the
incidence and arithmetic arguments.

\end{document}